\documentclass[11pt]{article}
\usepackage[letterpaper,left=25mm,right=25mm,top=23mm,bottom=23mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,array,color,fancyhdr}
\newcommand{\toprule}{\noalign{\hrule height .8pt\vskip 3pt}}
\newcommand{\midrule}{\noalign{\vskip 2pt\hrule height .5pt\vskip 3pt}}
\newcommand{\bottomrule}{\noalign{\vskip 2pt\hrule height .8pt}}
\definecolor{ink}{rgb}{.075,.263,.341}
\definecolor{teal}{rgb}{0,.392,.384}
\makeatletter
\edef\hashmark{\expandafter\@gobble\string\#}
\makeatother
\newcommand{\href}[2]{\leavevmode\pdfstartlink attr{/Border [0 0 0]} user{/Subtype /Link /A << /Type /Action /S /URI /URI (#1) >>}{\color{teal}#2}\pdfendlink}
\newcommand{\hd}[1]{\par\medskip{\large\bfseries\color{ink}#1}\par}
\newcommand{\src}[2]{\href{#1}{#2}}
\newcommand{\ee}[1]{\cdot 10^{#1}}
\newcommand{\byline}{\par\smallskip\textbf{Will Strinz}\quad
\href{https://orcid.org/0009-0007-7682-8284}{\small ORCID 0009-0007-7682-8284}\par\medskip}
\newcommand{\topic}[1]{\textbf{\color{ink}#1}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}

{\fontsize{24.88}{26}\selectfont\bfseries\color{ink} Nine transit dates constrain a\\TRAPPIST-1 relative periodic orbit\par}
\byline
\topic{Abstract.}
Can a specified repeating resonant chain reproduce historical transit dates?
We study a family of conservative first post-Newtonian orbits and a small
spatial neighborhood of each member. Seven Spitzer and two JWST dates
force an error exceeding 67 minutes at the printed dates and with
one quoted half-width of freedom per date. Even at three half-widths
the bound exceeds 66 minutes. Both orientations, every positive clock
rate and arbitrary revolution assignments are allowed. A distinct, non-repeating
arc can fit 159 dates closely. If it retains that earlier compatibility,
two other historical JWST dates force an error above five minutes.
Both conclusions are conditional on named continuous integration bounds.
They concern two specified regions of state space.
\hd{1 \quad The nine-date exclusion}
Dates below are BJD TDB minus 2450000. The printed epoch identifies a
data row. It imposes no revolution count. Let $e_j$ be prediction minus
date in seconds, after moving each date independently by at most $m w_j$,
where $w_j$ is its printed half-width in seconds. Define
\[
 D_9=\max_{j\in I}|e_j|,\qquad
 L_9=\max(D_9,|e_{\rm h140}-e_{\rm b1964}|).
\]
\begin{center}
\begin{tabular}{@{}lrr@{\hspace{9mm}}lrr@{}}
\toprule
$I$ & Date & $w_j$ (s) & $I$ & Date & $w_j$ (s)\\\midrule
b78 &7440.36499&16.416 & f58&8205.32761&23.328\\
c70 &7452.33467&12.960 & g0&7665.35136&41.472\\
d33 &7803.79084&39.744 & h59&8769.83809&46.656\\
e182&8770.47845&31.104& b1964&10289.8849446&0.84672\\
&&&h140&10289.88762392&25.8336\\\bottomrule
\end{tabular}
\end{center}
\topic{Theorem 1.}
Assume the repeating-orbit enclosures in Sections 2--4 and 10.
For every allowed mass, section point, orientation, fixed sightline,
epoch, positive clock rate, assignment of visible events and date
displacement, the following lower bounds hold. A missing required event
fails the test.
\begin{center}
\begin{tabular}{@{}crr@{}}
\toprule $m$ & $D_9$ at least (s) & $L_9$ at least (s)\\\midrule
0 & \textbf{4057.759942} & 4244.952268\\
1 & 4026.204769 & 4211.943824\\
3 & \textbf{3963.094421} & 4145.926937\\\bottomrule
\end{tabular}
\end{center}
The lag uses the same two displaced dates. It adds no independent
observation. The allowances have no statistical coverage interpretation.
Section 5 gives the proof. Section 7 introduces a different initial-value problem.
\newpage
\hd{2 \quad The dynamical and optical domain}
Set $G=m_0=1$ and, for $-1\le s\le1$, use planet masses
\[
10^{-6}(45.125,43.311,13.073+0.010s,23.293,35.082,44.521,10.983).
\]
Use canonical $(X_i,p_i)$, $w_i=p_i/m_i$, $r_{ij}=|X_i-X_j|$,
$n_{ij}=(X_i-X_j)/r_{ij}$, $U_i=\sum_{j\ne i}m_j/r_{ij}$.
The conservative ADM Hamiltonian $H=H_N+\lambda H_1$ includes all eight bodies. We take\\
 $\lambda=960682505569839/12500000000000000000000$ and $\eta=\sqrt\lambda$.
\begin{align*}
H_N&=\tfrac12\sum_i m_i(w_i^2-U_i),\qquad w_i^2=w_i\cdot w_i,\\
H_1&=\sum_i m_i(U_i^2/2-(w_i^2)^2/8)\\
&\quad-\sum_{i<j}\frac{m_i m_j}{4r_{ij}}
 [6(w_i^2+w_j^2)-14 w_i\cdot w_j-2(n_{ij}\cdot w_i)(n_{ij}\cdot w_j)] .
\end{align*}
Set total canonical momentum to zero and the mass barycenter at the origin
initially. Use $x=(X_i-X_0,w_i-w_0)_{i=1}^7$. Velocities are $H_{p_i}$.

\textbf{Branch.} The entrance $x_*(s)$ is the first knot of the planar
72-flight shooting zero selected by the \src{https://doi.org/10.5281/zenodo.25130869}{v2 family polynomial}
in the replay (both phases restored, fixed nominal integral levels).
Use the unique root in its $10^{-16}$ shooting ball. See the files\\
\texttt{family-polynomial.json} and \texttt{full-range-certificate.json}
in the full-orbit directory. The phase rows fix the b and d entrance
ordinates to the recorded constants.
The period $150<T<151$ and signed counterclockwise advance $\Theta<0$
give longitude gains $G_i=W_i+\Theta/(2\pi)$ in turns,
$W=(24,15,9,6,4,3,2)$. This selector excludes remote branches.

\textbf{Lift.} Let $D$ be the derivative of $(H,\mathbf J)$, with $\mathbf J$
total angular momentum, and let $N$ have columns the flow and axial
rotation generators at $x_*$. Take
\[
 x=x_*+u+z,\quad u\in\ker D\cap\ker N^\top,\quad
 \|u\|_2\le1.03\ee{-12},\quad z\in{\rm im}\,D^\top .
\]
Choose the unique local correction restoring those four levels,
$\|z\|_2\le10^{-24}$. The 36 orthonormal coordinates mix 24 planar and
12 physical vertical directions. Also allow the image under
$(q,w_{\rm rel})\mapsto(Jq,-Jw_{\rm rel})$, $J={\rm diag}(1,-1,1)$, for relative positions and proxies.

\textbf{Observation.} For a fixed unit vector $n$, $P=I-nn^\top$, solve
\[
 \ell=t-\eta n\cdot X_i(t)=t_0-\eta n\cdot X_0(t_0),\quad
 B=8000+S(\ell/T-\phi),\quad A=X_i(t)-X_0(t_0).
\]
Use the local stellar root $|t_0-t|<0.0017$. Require $|t|\le18500$,
$n\cdot A>0$ and a stationary local minimum on the continued trajectory of
$\|PA\|^2/2$ inside the apparent threshold (0.048 for witnesses, positive
and up to 0.060 separately for exclusions). A minimum caused only by clipping at a window edge
does not count. Missing required events fail.
Use one real $\phi$ and one rate, without instrument offsets or phase resets.
In the four-anchor test allow an arbitrary integer origin per planet.
\newpage
\hd{3 \quad From a reduced map to an inertial clock}
The clock sets a time unit $u_t=86400S/T$ seconds and length unit $c\eta u_t$,
with implied stellar gravitational parameter $(c\eta)^3u_t$.
For $35\le S\le37$ the length unit lies in $[1.670,1.767]\ee9$ m.
With $K$ the bound on $\|D^+\|$ times the level Hessian bound,
$\rho=1.03\ee{-12}$ and $d=10^{-24}$,
$K(\rho+d)^2/2<d$ and $K(\rho+d)<1$ give the lift by contraction.
At fixed member and frame the initial position and proxy blocks thus change
by at most \textbf{1.82 mm} and $8.561\ee{-8}$ m/s.
The proxies are momenta per mass relative to the star. This scale illustrates
how little of the observationally plausible state space the theorem tests.

\textbf{Shooting premise.}
The degree-12 predictor is checked on eight closed mass intervals with boundaries\\
$-1,-2/3,-1/2,-1/3,0,1/3,1/2,2/3,1$.
For shooting radius $10^{-16}$ the defect is below $9.83386\ee{-18}$
and contraction factor below 0.509614. The two omitted closing rows
follow by conservation and an invertible averaged two-row minor.
Uniqueness on shared faces and the nominal E36 inclusion identify one branch.
The packet supplies these interval premises and the spatial map estimates.

\textbf{Transport.}
Let $F$ be the return with signed time and rotation correction and
$L=DF(0)$ its isometry in the invariant norm. Put $r_*=9.25\ee{-8}$.
For the degree-11 modified energy $\mathcal E$, take the relative distortion
bound $\delta$ through the trial image radius $<9.334\ee{-8}$ and set
$H_*=(1-\delta)r_*^2$. The signed segment bounds give, on the input ball,
\[
 \|F x-Lx\|\le\beta r_*^2,\quad\beta r_*<0.011,\quad
 |\mathcal E(Fx)-\mathcal E(x)|\le D_*,\quad
 (\mathcal E_0+128D_*)/H_*<0.92^2.
\]
Since $\mathcal E(x)/H_*\ge\|x\|^2/r_*^2$ also on the trial image,
induction works forward. For $\|y\|\le0.92r_*$ the continuous map
$x\mapsto L^{-1}(y-(Fx-Lx))$ takes the closed ball strictly into itself.
Brouwer supplies a preimage and the same drift budget controls it.
Flow uniqueness identifies the reconstructed past. Each sign covers at least
19000 time units. Summing the signed corrections before taking magnitudes
bounds the same-time state error by
\[
 8.674\ee{-8}+128(3.710\ee{-10})(\sup\|f\|+\sup\|x\|)<6.10\ee{-7}.
\]
Here $f$ is the raw field. The coarse sector screen uses $10^{-6}$.
The refined affine timing bounds use $6.10\ee{-7}$.

\textbf{Continuous longitude.}
First-exit radial and torque estimates ensure positive winding.
Lift each knot by subtracting straight winding and checking the residual
argument and increment. Between knots charge $\sup|\theta''|\,\Delta t^2/8$
for linear interpolation. A sharper mass--time surface uses 16 substeps
per panel, total degree 16 and a continuous defect estimate, with planar
state error at most $2.9905137\ee{-12}$. Spatial transport is charged separately.
For an independent reading of the continuous bound, see
\texttt{SURFACE.md} for the normalized time defect, the initial uncertainty
on each panel and the propagation inequality. Interpolation is applied to
lifted longitude only after bounding angular acceleration along the flow.
\newpage
\hd{4 \quad From apparent minima to eight admissible boxes}
Both emission maps have positive derivatives. In arrival time, set
$V_k=\dot X_k/(1-\eta n\cdot\dot X_k)$ at the respective emissions.
With primes denoting arrival derivatives, the event and slope are
\[
 g=PA\cdot P(V_i-V_0),\qquad
 g'=\|P(V_i-V_0)\|^2+PA\cdot P(V_i'-V_0').
\]
Bounds on the star follow from canonical recoil and its ADM velocity.
Seeing h requires $|n_z|<0.0114$. In that strip front sectors give
$n\cdot A>0.9821$, $g'>0.16186$ throughout, and opposite strict face signs.
The complement misses the disk or lies behind the star. For subsets lacking h
use the separate planet visibility bounds. Direct nominal brackets also use
signed interval Picard boxes on substeps from each shooting knot and Taylor
remainders evaluated on the entire boxes. The endpoint tapes alone do not
bound intervening times.

\topic{Counting events without a period prior.}
Let $\theta_i$ denote lifted forward longitude in turns, $u=t/T$,
$\sigma=\pm1$ the orientation and $\psi$ a common azimuth in turns.
Then $\sigma\theta_i(\sigma u)=k_j+\psi+\epsilon_j$, with integer $k_j$.
The error covers the spatial and apparent-angle terms. Front-sector
uniqueness and positive winding order successive visible turns.

Set $R=86400S$ seconds per return. Any counterexample to a displayed
bound on page 1 matches every printed date within $B_*=4400$ s, since
$4244.952268+3(46.656)<4400$. For the b or h pair let $\Delta$ denote
its printed separation in seconds. The positive integer gap $k$ satisfies
\[
 G_i(\Delta-2B_*)/R-\alpha_i\le k\le
 G_i(\Delta+2B_*)/R+\alpha_i .
\]
Here $\alpha_i<1$ covers the range of the winding residual, both angular
errors and both delay allowances. The b span, $T>150$, $|t|\le18500$
and individual light delays below $0.0016$ imply
$R\ge150(\Delta_b-2B_*)/37000.0032$. Thus enumeration is finite.
Intersecting both clock ranges leaves 1,709 gap pairs before the mass test.

\topic{Eliminating the common phase.}
In each of 64 closed mass cells let $\varphi$ be the return coordinate at
the printed b78 pivot in the affine clock. For date offset $\Delta_j$,
enclose $k_j-G_i\varphi+\psi$ by $G_i\Delta_j/R$, the signed initial angle
and winding residual, the event error, the positive delay term
$[0,G_i^{\max}\mathrm{delay}_i/150]$ and $\pm G_i^{\max}B_*/R_{\min}$.
Subtract label offsets, using the enumerated gaps for the later b and h.
By shifting integer reference returns and a common integer, normalize the
b offset to zero and c to $0,\ldots,8$ since $W_b-W_c=9$. All physical
error budgets remain attached to the original emissions.

Use $G_i=fG_b+(1-f)G_c$, $f=(W_i-W_c)/9$, retaining signs. Enumerate each
possible integer, intersect pair constraints on $\varphi$, then intersect
the $\psi$ intervals. Only cells 35--42 (indexed from zero) survive, with
gaps $(1886,81)$, $\sigma=-1$ and offsets $(0,4,119,96,82,75,67)$.
No other dates constrain the screen.
\newpage
\hd{5 \quad Bounding the error over each closed box}
At the central azimuth and mass of a subbox, bracket a reference crossing.
Inverting the mean angular speed over the entire possible displacement
gives the following necessary enclosure for prediction in seconds relative
to day 8000,
\[
 O+R(a_j+b_j\Delta\psi+c_j\Delta s)+[-d_j,d_j].
\]
The common variables are the epoch $O$, the rate $R$ and the two offsets.
Only the polynomial part of the mass--time surface and the closure is
differentiated. Charge the continuous defect pointwise. For reciprocal
speed $b\pm e_b$, angular mismatch at most $B$, omitted angular error
$E$ and delay radius $e_L$ in returns, include
$R_{\max}[e_L+B e_b+E(b+e_b)]$ and coefficient rounding in $d_j$.
This step uses the positive lower angular speed and its curvature bound.

\topic{A rational lower certificate.}
Let $y_j$ be printed seconds relative to day 8000. Choose nonzero
integer weights $v$ on the dates and optionally on the lag. Combine the
lag weight into the h140 and b1964 entries with opposite signs to form
$z$ on dates. Require $\sum z_j=0$. With half-widths $p,q$ in azimuth
and mass, respectively, set
\[
 C=z\cdot a-p|z\cdot b|-q|z\cdot c|.
\]
Epoch cancels exactly. Bounding the weighted error both ways gives
\[
 \frac{\min(R_- C,R_+ C)-z\cdot y-\sum_j|z_j|(d_j+mw_j)}
      {\|v\|_1}
 \ \le\ \begin{cases}D_9&\text{dates only},\\ L_9&\text{with lag}.\end{cases}
\]
Only the affine clock expression takes its extrema at the endpoints here.
The nonlinear quantities already cover the full interval. The denominator
uses the weights before combining. The uncertainty cost uses the weights
after combining.

Bisect alternately in azimuth and mass as needed. A numerical linear
program proposes weights. The checker reconstructs the eight boxes and
their subdivisions and evaluates the displayed expression with exact
rationals, including every leaf. Rounding the minima down proves Theorem 1.

\topic{Which dates are essential?}
Among subsets of $I$ alone, the central date-only bound of 4057.759942 s
holds exactly for those containing d33, f58, g0, h59, b1964, h140 and at
least two of b78, c70, e182. To preserve all six lower bounds with the
same definition of each objective, e182 is also required.
The appendix gives the deletion proof and counterexamples.
\newpage
\hd{6 \quad The full sample and the historical conjunction}
Take the decimal dates in \src{https://arxiv.org/html/2006.13826v1\hashmark A1.T13}{Ducrot et al., Table 13}.
A rational median-slope cycle check drops b334 and d90 from 159 rows before fitting.
Retain even the 0.42-day half-width at f$-1$. Counts from b to h are
$(53,39,19,17,13,9,7)$. Add b1964 and h140 at 10289.8849446 and 10289.88762392
from \src{https://arxiv.org/html/2409.11620v1}{Agol et al.\ (2024)}.
Dates are BJD TDB minus 2450000. The historical lag is $+231.493248$ s.
Write $r$ for the Spitzer errors and $b,h$ for the two added errors,
all computed as prediction minus measurement in seconds.

\topic{Corollary 1.}
Over the domain of Section 2 with unrestricted $S>0$, the following
intervals contain the infima in seconds. Apply the Section 1 shifts
independently to \emph{all} 159 rows. The same shifted b and h enter
their dependent lag. Each objective is optimized separately.
\begin{center}\small
\begin{tabular}{@{}cll@{}}
\toprule $m$& Peak on 159 dates & Peak including $h-b$\\\midrule
0 & $[4057.984432,4058.373905]$ & $[4245.139672,4245.537306]$\\
1 & $[4026.429303,4026.819019]$ & $[4212.131499,4212.529010]$\\
3 & $[3967.053383,3967.417215]$ & $[4147.511461,4147.876034]$\\\bottomrule
\end{tabular}
\end{center}
The nine-row cover applies by restriction. Pairing each remaining date
with its same-planet pivot forces a unique integer difference even with
the two width allowances. Reapply the Section 5 dual to all rows.
The upper witnesses bracket the actual roots on edge-on reference
orbits. For the unshifted Spitzer rows alone the original RMS and peak
infima lie in $[1826.435112,1826.645458]$ and $[3750.812648,3751.204765]$ s.
See the appendix for the pair cut and uncertainty convention.

\topic{Two further tests restrict the clock.}
For $35\le S\le37$ days per return the greatest number of Spitzer matches
within 300 s each is \textbf{98}, or \textbf{82} if both historical dates must
also match within 300 s each. These sharp counts allow skipped revolutions.

Sweep closed phase bands outward on a $10^{-12}$-turn grid, removing an
interval just after its last included integer. Sum planetary maxima and refine
by common phase, mass and rate. Giving each required extra band weight 158
isolates solutions matching both. The replay includes attaining witnesses.

\topic{Four anchors.}
With the same 35--37 day scale and the printed revolution differences, matching just
b78, b958, h0, h59 within 300 s each forces a predicted h140 minus b1964
lag of at least \textbf{4279.458553 s}. Both orientations admit exact
four-anchor fits. Use seconds for the four times. Let $b_0,b_1$ correspond to days 7440.36499 and 8769.94191 and
$h_0,h_1$ for 7662.55449 and 8769.83809 days. Put $p=1006/880$, $q=81/59$.
The affine extrapolation
\[
 (h_1-b_1)+q(h_1-h_0)-p(b_1-b_0)>10111.335953\ {\rm s}
\]
changes by at most $600(1+p+q)$ s under the anchor tolerances.
For each planet subtract that extrapolation from the final event.
The resulting three coefficients annihilate epoch and linear drift.
Bound the remaining nonlinear terms at a shared phase per planet over
64 mass cells and 1728 phase cells, allowing the phases to vary independently.
The all-view bound in \texttt{SIGHTLINES.md} gives the stated 4279.458553 s.
Even $231.493248+600$ s falls short by over 3447 s.
Within the repeating comparison the finite-speed convention shortens the
spacing by 23.41--26.69 s at unchanged calibration. The separate stellar
emission leg accounts for less than 0.027 s.

\newpage
\hd{7 \quad A different state fits the earlier dates}
The exclusion depends on the chosen neighborhood. We now leave the
shooting family altogether. Fix the same ADM equations with $s=0$ and
the exact dyadic state recorded in \texttt{joint/state.txt}. This state was
constructed after the b/h measurements were known. The full raw ball
$\mathcal B$ has radius $3.44693\ee{-16}$ in all 42 dimensionless
relative position and momentum-proxy coordinates, with no requirement
to preserve the four section levels. Use the recorded direction of the
initial-value problem, without adding a time-reversed trajectory.
The planet emission window is $[-2400,10000]$.

Keep the moving-star light equation of Section 2. Write
$B=B_0+U\ell/86400$ with $B_0$ in days and $U>0$ in seconds per unit
model time. No return period enters this clock. A calibration uses
one sightline and one such affine clock for every event.

\topic{Proposition 2 (conditional calibration).}
Assume the signed flow, variation and event enclosures of Section 10.
Choose any state in $\mathcal B$, any tilt $|n_z|\le0.006$, and any
target triple consisting of printed b78 and independent choices of b1964
and h140 within their respective six-reduction hulls. For each choice
there exist an azimuth, an epoch and a positive rate interpolating all
three targets. Apparent radius 0.048 suffices. This remains true when
the target intervals are enlarged on each side by $(1,0.2,1)$ seconds.

\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule Targets & Spitzer peak at most (s)& Largest ratio at most\\\midrule
Product of hulls &138.319701&2.777347\\
Padded product &140.187463&2.921089\\\bottomrule
\end{tabular}
\end{center}
The peak compares to the 157 unchanged Spitzer dates. The ratio is the
largest absolute error divided by its own quoted half-width over all 159
original dates, including the printed Agol values. Reductions reuse photons.
The choices of calibration may change with the state, tilt and triple.
For reproducibility, the exact hulls are the rational endpoints in
\texttt{results/triple.json}, under \texttt{tests/reductions/targets\_s},
divided by 86400 for days.

\topic{Argument.}
On each signed step the ADM graph bounds the polynomial defect throughout
the step. Variational bounds propagate the dyadic rounding and nonlinear
remainder. Eliminate the affine clock using the two b events. Opposite
signs of the h residual bracket an azimuth for every allowed input, with
at least 9.097 s margin even after padding. Its derivative exceeds
216403 s/rad on the calibration interval. A second sign test localizes the
solution to $|\psi|\le10^{-4}$ radians in this chart. There the front
coordinate exceeds 1.001530, the arrival slope exceeds 0.183420 and each
impact is below 0.032303. Bounding the other arrivals at this same
calibration gives the table. See \texttt{JOINT.md} for the signed tests.
\newpage
\hd{8 \quad A historical contradiction for the finite arc}
Use two other rows from the previously opened Agol (2024) table.
Both epochs are disjoint from the 159 earlier constraints. Here
\emph{earlier} refers to the order of the tests. This comparison is
retrospective. It makes no assumption of statistical independence.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule Row & BJD TDB minus 2450000 & Half-width (s)\\\midrule
d549 &9893.313946 &5.1840\\
f265 &10111.185753 &3.7152\\\bottomrule
\end{tabular}
\end{center}
\topic{Theorem 3 (conditional extension test).}
Assume the signed IVP and mesh bounds of Section 10. For every state
in $\mathcal B$ retain the same finite window. Allow every fixed sightline,
every $B_0$, every $U>0$, arbitrary integer assignments and apparent
cutoffs up to 0.060. Require compatibility with the earlier 159 dates as
specified below. Under that condition the larger of the absolute d549
and f265 errors is at least the tabulated number of seconds, allowing
each of these two dates independently to move by $m$ of its own widths.
All 161 matches must use the same clock and view. Missing events fail.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule Earlier condition & $m=0$ & $m=1$ & $m=3$\\\midrule
Wide &\textbf{358.294140}&353.863746&\textbf{345.002959}\\
Padded anchors &419.805257&416.090057&408.659657\\
Capped widths &415.305147&410.870365&402.121803\\\bottomrule
\end{tabular}
\end{center}
Wide allows 300 s on each Spitzer row and 300 s beyond each independent
b/h hull. Padded anchors allows 300 s elsewhere and requires the three
padded target intervals of Section 7. Capped widths allows the smaller of
300 s and three printed widths at each earlier row. In particular no
wide-compatible calibration can add both dates at 300 s, even at $m=3$.

\topic{Proof.}
The signed eighth-step mesh and curvature bounds enclose unwrapped
longitude between knots. The earlier constraints leave three coarse
wide charts. Affine separation removes two. For both added rows require
an error at the printed center of at most 450 s, since outside this gate
even $450-3(5.184)=434.448$ exceeds all the bounds. For each condition
the surviving b1964 index is 1964 and the added relative turn differences
are forced to $-1415,-1699$. Use the entire gate in bounding phase,
reciprocal speed and delay.

At trial level $g$ use two affine inequalities per date in epoch, rate
displacement and rate times angular displacement. Add $g+mw_j$ on the
two new dates. Positive rational row weights annihilate all three
coefficients with weighted right side $-1$. If $C>0$ is their total weight
on the added rows, feasibility requires level at least $g+1/C$.
The central wide support uses b222$-$, d549$+$, f265$-$, h59$+$.
The exact supports are in \texttt{tight.json}.

These bounds apply even if the azimuth and clock are chosen afresh
subject to the earlier inequalities. They do not preclude fits from
other initial states. A separate common-tolerance calculation in the
appendix lets all 161 residuals compete for one tolerance. It no longer
imposes the wide 300 s test on the earlier rows.
\newpage
\hd{9 \quad What the numerical forecasts can establish}
\src{https://arxiv.org/html/2611.04332v1}{Ormel, Yi \& Huang's fixed-point approach}
motivates a split into two angular rates. Much larger improvements come from
motion toward \src{https://arxiv.org/abs/2010.01074}{Agol et al.'s 2021 TTV solution}.
One amplitude (1.004051) along an osculating Jacobi direction to that
\src{https://zenodo.org/records/4060252}{published template}, one rotation and
two clock constants give the first primary model. Its template uses wider
historical data. The second primary fits 28 Jacobi coordinates using Spitzer.
All three fitted coupled examples below evolve under the nominal ADM equations.
\begin{center}
\small\begin{tabular}{@{}lrrrr@{}}
\toprule
&\multicolumn{3}{c}{RMS error (s)}&Predicted\\
& Spitzer& b/e (22)& Ground (8)& h$-$b (s)\\\midrule
Archived reverse geometry&2197.00&13273.17&1339.40&35253.03\\
Seven affine clocks&618.80&1336.52&89.05&9888.34\\
Two rates (\texttt{rate5})&1755.51&6016.19&767.98&9513.74\\
2021 with arrival correction&44.50&183.67&26.76&$-1599.63$\\
One shape direction&47.78&171.15&51.70&$-1750.80$\\
Spitzer only, 28&26.52&160.90&25.07&$-1341.61$\\
Spitzer only, 14 (secondary)&74.93&101.74&31.13&$-1780.53$\\
\bottomrule
\end{tabular}
\end{center}
The archived geometry was fixed before this comparison. Theorem 1 optimizes
a different question. All three coupled fits miss the historical sign.
Agol et al.'s updated 2024 array, scored after opening and incorporating
earlier JWST data, gives \textbf{116.49 s} on b/e, better than both primaries.
We infer neither a minimal dimension nor superiority to modern TTV models.

Local locks on 26 December 2026 at about 22:45:22 UTC bound 14 arrays
and the estimator before test flux analysis and scoring. The roster used
headers. Previously opened 23 JWST and 11 other rows were historical.
Eleven separate NIRSpec visits (6456 and 9256) yielded b/e pairs.
Three open visits were controls. Ground epochs test interpolation.
These public data and local hashes give no external time attestation.

\topic{Estimator dependence.}
The empirical estimator uses paired edges near Spitzer affine predictions
and symmetric profiles with a spline baseline. It uses 18 s bins and a
30 s comparison. Both flagged events in visit 007 of program 9256 remain.
The alternate e544 estimate shifts by $+30.212$ s. Four of 51 archived
Windows versus Apple timing comparisons exceed the prescribed 0.25 s
tolerance, all in the primary reduction of that visit. The e shift is
$-8.615$ s. Two starts on the same Windows objective converge to different
local solutions with penalized half-losses 1888.028203 and 1888.227088.
The refined e centers differ by 8.622 s. This is a failed portability test.
The frozen primary scores still use the Apple values.

\topic{Hubble.}
Under the padded calibration of Section 7, h74 differs from both
published central times by more than 300 s. At h35 and h58 the
Gressier central values lie within 300 s, while the Garc\'ia values
do not. These are comparisons with reductions of the same visits.
We accept no h74 point measurement. Neither theorem uses HST.
\newpage
\hd{10 \quad Evidence and limits of the computation}
\topic{Repeating premise.}
Theorem 1 and Corollary 1 take as inputs the native shooting enclosures
for the E36-connected branch, the inverse and physical column estimates,
the spatial lift and signed transfer bounds, and the continuous reference
surface and event enclosures. A fresh isolated assembly from the archived
records verified that 78 signed cells cover 82 original panel domains
over 72 panels. On panels 37 and 53, one signed cell covers four and
two original domains respectively. The assembly
reproduced the original eight-interval full-range certificate byte for
byte. The 64 uniform screening cells in Section 4 serve another purpose.

\topic{Finite-arc premise.}
Proposition 2 and Theorem 3 require the native signed per-step IVP
defect and variational transport inequalities for the joint ball, with
coordinate and event bounds over the whole window. The secondary mesh
has 19,200 backward and 80,000 forward eighth steps for the joint arc.
The native records include meridian information and running bounds at
checkpoints. They do not retain all per-step defect polynomials and
variational matrices. Independent integration requires rebuilding the
native kernels and regenerating those inequalities. Neither checking a
hash nor matching endpoint samples supplies them.

\topic{Replay.}
The earlier ledger covers 62 components and 241 invocations with archived
native evidence. It preserves unsuccessful attempts. In this revision
the compact checker reconstructed the integer cover and every support
without the proposing optimizer. It rejected a corrupted weight.
The joint calculation rebuilt the continuous geometry from the signed
records. The accompanying guide separates these checks from a native rebuild.

\topic{Numerical portability.}
The Windows angular ledger is canonical. Apple silicon changed 138
endpoints by at most $1.138\ee{-12}$ turns. An independent interval
audit at 31,808 interior knots and both seams proves containment in
the original residual boxes after interpolation, with margin
$2.2921\ee{-5}$ turns. For the score files, left-to-right summation
reproduces the archived bytes. Compensated summation changes 59 floating
margin fields by at most $7.28\ee{-12}$ s, leaving both CSVs identical.
Neither result repairs the extraction discrepancy in Section 9.

\topic{Scope.}
The model omits spin, tides, dissipation and additional bodies.
The optical rule omits light bending, Shapiro delay, stellar activity
and photospheric timing biases. These tests neither identify the observed
architecture nor establish long-term stability outside verified domains.

\topic{Provenance and assistance.}
The linked publications identify the source tables and comparison models.
The replay inventory records row filters, observation identifiers, hashes
and split history. AI assistance was used in mathematical exploration,
programming, numerical checks and manuscript preparation.
\topic{Software.} \emph{Verified timing bounds for a TRAPPIST-1 relative
periodic orbit --- replay companion}, v1.0.0. See the companion README
for the scope of the executable checks.
\newpage
\hd{Appendix A \quad A compact audit of the nine dates}
For each subset ask whether \emph{every} allowed model has date-only
peak at least 4057.759942 s on those rows at their printed values.
Keep the physical domain and the free positive clock of Theorem 1.
Missing events matter only on required rows.

\topic{Three deletions preserve the threshold.}
Dropping b78, c70 or e182 separately leaves 11, 35 or 38 candidate
boxes respectively in a second enumeration. For this enumeration use
b1964 and h59 as pivots. Work in reciprocal rate. Each date's integer
offset satisfies
\[
 K_j=G_i\varphi-\psi+A_j+B_j/R
\]
with interval intercept and slope as in Section 4. Here $B_j$ denotes
a slope, including the 4400 s timing budget. Normalize the b1964
offset to zero and that of h59 to one of $66,\ldots,87$, a full
residue system modulo 22. For $p=W_i-2$, $q=22-p$, subtract $p$
times the b equation and $q$ times the h equation from 22 times the
date equation. Both unknown phase terms cancel. Enumerate the remaining
integers while intersecting the necessary reciprocal-rate intervals.
The h pair has a strictly positive turn gap. Intersect all original
pair and azimuth bounds again. Applying the Section 5 supports gives
central lower bounds of 4057.990596, 4057.766522 and 4057.766524 s.

\topic{Six single deletions and three double deletions fail.}
These are upward-rounded upper bounds from individual bracketed
witnesses. The columns list the dates omitted, with
$B={\rm b78}, C={\rm c70}, E={\rm e182}$.
\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule Omit & d33& f58& g0& h59& b1964& h140\\\midrule
Peak (s)&3865.126&3850.330&2166.792&3080.532&3731.517&3941.772\\\bottomrule
\end{tabular}

\begin{tabular}{@{}lrrr@{}}
\toprule Omit & $B,C$ & $B,E$ & $C,E$\\\midrule
Peak (s)&1418.522&715.457&3365.268\\\bottomrule
\end{tabular}
\end{center}
Every remaining failing subset inherits one of these witnesses by
restriction. This proves the date-only classification without assigning
a cycle to a missing observation.

\topic{All six entries.}
For the two deletions $B$ and $C$ the checker verifies every column
and row of Theorem 1 directly. With $E$ omitted an explicit central
witness has lag-inclusive peak at most 4229.376 s, below 4244.952268 s.
Thus exactly the full set and the two single deletions $B$ or $C$
preserve all six entries. This argument keeps both lag endpoints when
testing the lag. It says nothing about minima on unrelated data, a
lag alone with altered event requirements, or arbitrary replacements.
\newpage
\hd{Appendix B \quad Two minimax problems}
\topic{Repeating family, 159 rows.}
For a counterexample at level $H$ in Section 6, the nine pivot rows
still lie within 4400 s of their printed dates. On each surviving box,
a remaining row $j$ and the pivot $k$ of planet $i$ have turn
difference in
\[
 \frac{G_i}{R}\big[y_j-y_k\pm(2H+m(w_j+w_k))\big]
       +[-\alpha_i,\alpha_i].
\]
Every such interval contains just the printed integer difference,
including for the wide f$-1$ row. All 159 dates then enter a single
affine support calculation. For the upper endpoint choose a fixed
reference orbit, epoch, azimuth and rate. Use opposite signs at
the bracket faces and enclose both stellar delay and arrival time.
Clip the midpoint residual to $[-mw_j,mw_j]$ to select one allowed
displacement per date. Charge the full remaining interval, subtracting
the two displaced residual intervals for the lag. This is a sufficient
construction and need not optimize the displacements.

\topic{Finite arc, 161 rows.}
Keep the state, window, optical rule, arbitrary assignments and clock
of Theorem 3. Keep the first 159 \emph{printed dates fixed}, including
the Agol b/h centers. Use no reduction hulls and impose no prior
300 s constraint. Permit only d549 and f265 to move independently by
$m$ quoted half-widths. Take the infimum of the largest absolute
residual over all 161 rows, allowing those shifts. No separate lag row
is included. Under the same signed IVP premises this infimum lies in
the following intervals.
\begin{center}
\begin{tabular}{@{}crr@{}}
\toprule $m$ & Lower (s)& Upper (s)\\\midrule
0&345.445014&346.678455\\
1&341.983932&343.208391\\
3&335.061768&336.268263\\\bottomrule
\end{tabular}
\end{center}
At each lower endpoint, test that common tolerance on the original
159 dates and add $mw_j$ to the tolerance of each new row. Recompute
the period and integer constraints from scratch. Three charts remain
with b1964 indices 2012, 1988 and 1964. Exact positive combinations
of the signed inequalities on each chart have zero coefficients and
negative right side. Conversely, one edge-on calibration per row of
the table gives 161 directed crossing brackets with strict signs,
positive slopes and the stated tolerance after the allowed shifts.

The two tables answer different feasibility questions. Neither is
a statistical comparison of model classes. The companion contains all
supports, witness parameters and replay commands.
\clearpage
\lhead{\small\color{ink}SUPPLEMENT \quad / \quad HST GO 15304}

{\fontsize{24.88}{26}\selectfont\bfseries\color{ink}What the HST cadence can measure\par}
\byline
\topic{Decision.} Keep h74 out of a point-timing fit. The historical
non-repeating arc disagrees with published HST center estimates under
the five-minute rule. The observations do not establish a reliable
independent h74 midpoint in this analysis. Neither the nine-date
exclusion nor the separate d549/f265 test uses HST.

\hd{S1 \quad Missing contacts and the choice of center}
\src{https://arxiv.org/abs/2203.13698}{Garc\'ia et al.} and
\src{https://arxiv.org/abs/2112.05510}{Gressier et al.} used the same
HST/WFC3 G141 visits. The two reductions and our calibrated FLT pilot
share photons. The pilot did not repeat detector processing at the
individual-read level. The table reports retained integrations overlapping
partial phases at each optimizer location for the assumed geometry.
Profile span includes gaps between disconnected timing solutions.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule Visit & Used & Ingress / egress & RMS (ppm) & Span (s)\\\midrule
h35&41/61&3 / 0&1343&904\\
h58&33/51&3 / 0&150&96\\
h74&33/51&0 / 0&161&656\\\bottomrule
\end{tabular}
\end{center}
All three fail the pilot's requirement to sample both contacts.
At h35 a possible planet c overlap complicates the baseline.
The sampled h58 ingress provides a useful comparison.
At h74 exposure \texttt{idhs04g1q} ends 49.2 s before egress starts at
the pilot center. At the Garc\'ia center two retained integrations sample
egress. At the Gressier and historical joint centers none do.
A changed mask moves the h74 pilot center by 1903 s and degrades the RMS
to 600 ppm. Numerical agreement between transit templates cannot resolve
this baseline ambiguity.

\hd{S2 \quad A locally locked injection experiment}
For each visit we kept the 51 real exposure midpoints, gaps, HST orbit
and sequence numbers. We used the recorded geocentric BJD TDB times
without a second barycentric correction. Synthetic normalized flux
replaced the measured flux. The circular template uses period
18.7672745 days, scaled semimajor axis 109, impact parameter 0.448,
radius ratio 0.059 and quadratic limb coefficients $(0.19,0.36)$.
An independent disk integral and 32-node Gauss--Legendre quadrature
integrate the transit times its baseline over 112.007996 s per exposure.
The largest change at 64 nodes was below 0.010590 ppm.

Cross seven visit/center choices with two ramps and two noise laws.
Each cell has 64 seeded trials, giving 1,792 curves. The estimator receives
the cadence and synthetic flux. Truth is used for scoring after recovery.
The lock is local, the cadences were previously inspected and there was
no external blinding or time attestation.
\newpage
\hd{S3 \quad Recovery, abstention and false exclusions}
Use a linear visit trend and a falling exponential ramp. In R0 its
amplitude is 2000 ppm and its decay time 300 s. In R1 these are
12000 ppm and 600 s on the first orbit, then 2000 ppm and 450 s.
Both noise laws have 160 ppm marginal standard deviation. The second adds
within-orbit correlation $0.5\exp(-|\Delta t|/300\,{\rm s})$ off diagonal.

The primary fit drops orbit one and the first two integrations of each
later orbit and uses a quadratic in elapsed orbit time. Alternatives
cross the two masks and two baselines. The second mask drops only the
first exposure of each orbit. The exponential alternative profiles four
decay times with a separate amplitude for orbit one when retained.
All 7,168 fits use a 15-subinterval transit template and a full-visit
search at spacing at most 8 s. Refine up to twelve sampled minima per
decay choice. The numerical profile set can miss sub-grid structure.

\topic{Locked gate.}
Each primary cell requires absolute median signed error at most 60 s,
at least 61/64 recoveries within 300 s, at least 58/64 profile sets
containing truth with total span at most 600 s, and median absolute
paired shifts at most 120 s against each alternative. Boundary or
invalid primary fits fail the median gate. Every cell at a visit must
pass. The profile threshold is empirical, with no nominal confidence level.

\begin{center}\small
\begin{tabular}{@{}llrrrrr@{}}
\toprule Visit & Center & Cells passing & Within 300 s & Short hit & Abstain & False\\\midrule
h74 & Garc\'ia &4/4&256&241&0&15\\
& Gressier &0/4&197&40&203&13\\
& Historical joint &0/4&158&16&234&6\\
& Pilot &0/4&246&183&56&17\\\midrule
h58 & Garc\'ia &1/4&254&234&8&14\\
& Gressier &1/4&256&235&0&21\\
& Pilot &2/4&256&239&0&17\\\bottomrule
\end{tabular}\end{center}
Each row pools 256 primary trials for description only. Count a boundary
or span above 600 s as abstention. Of the others, a short hit contains
truth and a false exclusion omits it. These last three columns partition
the trials. This descriptive rule does not change the locked decision.

\topic{Neither visit passed.}
At h74, 493 of 1,024 trials abstained and 51 of 531 short reports
missed truth. At h58, 8 of 768 trials abstained and 52 of 760 short
reports missed truth. At h58 the alternative mask with a quadratic
shifted median paired centers by 145--334 s in all six R1 cells.
The synthetic stress cases demonstrate sensitivity at fixed dynamics.
They cannot assign the observed discrepancy to a physical cause or
calibrate real-data coverage. See \texttt{INJECTION.md}, \texttt{cells.csv}
and the per-cell checkpoints in the companion injection records.
\newpage
\hd{S4 \quad Which published estimates disagree?}
For the padded calibration of Proposition 2 use the tilt cap 0.006 and
the signed HST predictions on the same joint ball. In seconds, subtracting
each reported center from the corresponding predicted interval gives
the following outward-rounded bounds.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule Visit & Garc\'ia et al. & Gressier et al.\\\midrule
h35 & $[575.71,601.18]$ & $[-80.93,-55.46]$\\
h58 & $[556.56,581.22]$ & $[225.65,250.30]$\\
h74 & $[1789.97,1814.07]$ & $[1245.65,1269.75]$\\\bottomrule
\end{tabular}
\end{center}
The 300 s test therefore gives different decisions for the first two
visits. At h74 both comparisons fail. Even the whole interval between the
two central values with 4.32 s outward padding leaves at least
1241.337172 s discrepancy there. This conditional calculation says
nothing about which baseline best estimates a center.

\hd{S5 \quad A two-point limit under synthetic correlated noise}
This additional calculation is retrospective and separate from the locked
gate. Compare just the h74 Gressier and historical joint injection centers,
1257.70 s apart. Give the estimator the R0 baseline, the primary mask
and the two possible synthetic means. Define the means by the archived
binary values in \texttt{gaussian.json}, generated by the locked 32-node
model. Give the 33 fluxes Gaussian noise with scale 160 ppm and the
within-orbit correlation of S3. This is an ideal continuous Gaussian
experiment on those fixed mean vectors.

Let $C$ be the correlation matrix and $b$ the difference of the means
divided by the noise scale. The equal-prior likelihood test thresholds
the projection onto $C^{-1}b$ halfway between projected means. Its error
is $\Phi(-d/2)$, $d^2=b^\top C^{-1}b$. The exponential covariance
kernel is positive semidefinite on each orbit, hence $C\succeq I/2$.
For a proposed solution $z$ with residual $r=b-Cz$,
\[
 d^2=z^\top(b+r)+r^\top C^{-1}r
 \le z^\top(b+r)+2r^\top r .
\]
Interval evaluation gives $d<3.775010$ and risk above 0.02954.
Any reported center within 300 s identifies the closer hypothesis,
since the acceptance windows are disjoint. Thus for at least one of
these two synthetic inputs, any estimator has probability above
2.954 percent of missing that tolerance or abstaining. This lower
bound concerns total failure, not error conditional on reporting.
It gives no coverage guarantee for real HST observations.

\par\medskip
{\small
\topic{Mission acknowledgements.}
The timings reported by Ducrot et al.\ draw on observations with the
Spitzer Space Telescope, operated by the Jet Propulsion Laboratory,
California Institute of Technology, under contract with NASA.
The photometric checks and cadence study used data from the Mikulski
Archive for Space Telescopes at the Space Telescope Science Institute
(STScI), including NASA/ESA Hubble Space Telescope program 15304
and NASA/ESA/CSA James Webb Space Telescope programs 1981, 6456
and 9256. The Association of Universities for Research in Astronomy
operates STScI under NASA contracts NAS5-26555 for Hubble and
NAS5-03127 for Webb.\par}
\end{document}